\pdftrailerid{}

\documentclass[11pt]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[hmargin=1.05in,vmargin=0.98in]{geometry}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfsubject={Mathematical physics: coherent spin intertwiners and thermal jump forms},pdfkeywords={coherent spin intertwiners; vector charge; spatial dipole; reversible jump process; Dirichlet forms; spin semiclassics; scalar tensor operators}}
\makeatletter
\long\def\@makecaption#1#2{\vskip\abovecaptionskip\small\noindent\textbf{#1.}\enspace#2\par\vskip\belowcaptionskip}
\makeatother
\hypersetup{pdftitle={Bounded-activity quantization of a vector-moment spin collision},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\dd}{\,\mathrm d}\newcommand{\R}{\mathbb R}
\newcommand{\HS}{\mathrm{HS}}\newcommand{\cH}{\mathcal H}
\title{Bounded-activity quantization of a vector-moment spin collision}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}\maketitle
\begin{abstract}
Three classical unit spins can reverse their scalar chirality while preserving both vector charge and its spatial dipole. We quantize this noncanonical reflection by averaging a coherent transition and pairing the resulting scalar operator with its adjoint. A determinant weight yields a spin-independent operator bound on the total local jump activity without a label cutoff. At infinite temperature the quadratic forms of fixed smooth spin observables converge to the constant-rate classical jump form. Local spin motion has a positive limit, while the dipole loss vanishes in this normalization but is strictly positive at finite spin whenever local motion is nonzero. Complementarily, the minimum dipole loss relative to local motion among total-spin scalar operators on consecutive unit-spaced sites is exactly \(1/(3\lfloor S\rfloor+2)\) on three sites and of order \(S^{-4/3}\) on four. The form limit concerns one collision and does not imply convergence of time correlations or a fourth-order transport law.
\end{abstract}
\section{A collision that is not a spin rotation}
Put three mutually orthogonal spins along the coordinate axes. Their sum \(Q\) and the endpoint difference \(D\) span a plane. Mirroring all three axes in that plane keeps \(Q,D\) fixed, changes handedness, and moves the individual spins by a total squared distance of four. This elementary motion is inaccessible to canonical dynamics with both vector moments as exact symmetries. Figure~\ref{fig:reflection} shows this collision viewed along its conserved charge. It suggests a different question. Can a charge-conserving quantum process imitate the motion at large spin, without paying for rare transitions with an unbounded jump rate?

Our answer concerns the local equilibrium form, not the full time evolution. The quantum jump is an average of transition amplitudes over common rotations, not a measurement followed by repreparation. An orbital determinant normalizes both its largest possible activity and its thermal form. The former assertion is uniform over quantum states. The latter tests fixed observables in the tracial state and has a weaker meaning. Alongside this construction we quantify the finite-spin obstruction by minimizing a scalar tensor's dipole defect on a short interval. We first describe the classical geometry, then prove the uniform estimate and identify the limiting form. We finish with the rigidity calculation, finite controls, and an example showing why a dynamical limit remains open.

\subsection{Reflection on a fixed-moment fiber}
Let \(\mathrm d\nu\) be normalized product area measure on \(X=(\mathbb S^2)^3\). Write \(n=(a,b,c)\) from left to right at positions \(-1,0,1\). Set
\[
 Q=a+b+c,\qquad D=c-a,\qquad k=Q\times D,\qquad \chi=a\cdot(b\times c).
\]
For \(k\ne0\), let \(R=I-2kk^{\mathsf T}/|k|^2\) and \(m=Fn=(Ra,Rb,Rc)\); take \(R=I\) and \(F=\mathrm{id}\) when \(k=0\). The map commutes with common rotations, preserves lengths, \(Q,D\) and pairwise inner products, and is an involution. Since \(a\cdot k=c\cdot k=\chi\), its increments are \((v,-2v,v)\), where \(v=-2\chi k/|k|^2\). Reflection reverses \(\chi\); on the exceptional set \(\chi=0\). Its change in the second spatial moment \(a+c\) is \(2v\).

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\linewidth]{assets/reflection.pdf}
\caption{\textbf{The orthogonal trimer.} The arrows are the projections of the three spins onto the plane perpendicular to \(Q\): (A) the input \((a,b,c)\); (B) its reflection \((a',b',c')=Fn\). All three have the same hidden component \(1/\sqrt3\) along \(Q\), unchanged by reflection. Their vertical components along \(Q\times D\) reverse. The two outer tips shift equally, preserving \(D=c-a\); the middle tip shifts twice as far in the opposite direction, preserving \(Q\).}\label{fig:reflection}
\end{figure}

Although \(R\) depends on \(n\), the reflection preserves product area. To see this without choosing conditional measures, let \(\bar f(n)=\int_{O(3)} f(hn)\dd h\) be the orbit average of a bounded test function. The map \(F\) is \(O(3)\)-equivariant: an improper rotation also changes the sign convention for \(k\), which disappears in \(kk^{\mathsf T}\). Hence \(\overline{f\circ F}(n)=\bar f(Fn)=\bar f(n)\), the last equality holding because \(Fn\) is in the same orthogonal orbit as \(n\). Integrating against the invariant measure \(\nu\) proves the claim, including the exceptional convention. Together with \(F^2=I\), this gives reversibility of a constant-rate Poisson reflection.

On a regular open four-site block, full fiber moves could access two tangent directions. Indeed the differential of the six constraints has rank six: a three-site variation preserving both moments has shape \((v,-2v,v)\), and tangency forces \(v=0\) when the three spins are linearly independent. The four-site kernel therefore projects isomorphically onto the tangent plane at its first site. For \(N\) spins with each consecutive triple independent, eliminating the leftmost site successively shows that the \(N-3\) overlapping four-site kernels are independent and span the \(2N-6\) dimensional global constraint tangent space. This local statement for all four-site fiber directions does not establish connectivity or ergodicity of the discrete trimer map.

For overlapping triples on a chain, a jump at center \(j\) changes the unnormalized vector Fourier sum by \(e^{ipj}(2\cos p-2)v\). For \(N^{-1/2}\sum_j e^{ipj}n_j\) at unit Poisson rate per center, the sum of component Dirichlet losses is exactly \(\tfrac12(2-2\cos p)^2\int |v|^2\dd\nu\). The periodic formula is for Fourier modes, not conservation of a real unwrapped global dipole across a seam. Neither this identity nor reversibility supplies a mixing rate.

The canonical obstruction is classical as well as quantum \cite{G}. For distinct site positions \(x_j\) let \(M_r^\alpha=\sum_j x_j^r S_j^\alpha\). Then
\([M_r^\alpha,M_s^\beta]=i\epsilon_{\alpha\beta\gamma}M_{r+s}^\gamma\), with the analogous Poisson identity on classical spin spheres. Commuting with all components of \(M_0,M_1\) forces commutation with every \(M_r\). A Vandermonde inversion separates the individual sites. Because each site representation is irreducible, this joint commutant on the tensor product consists only of multiples of the identity. For the unital reversible dissipators below, exact invariance of an observable implies its commutators with the jumps vanish by the positive Dirichlet identity. More generally, a faithful invariant state is a sufficient hypothesis for fixed observables of a channel to form an algebra \cite{M}. The noncanonical reflection is not a counterexample to either obstruction.

\section{A strongly conserving quantum generator}
Fix \(S\in\{\frac12,1,\frac32,\ldots\}\), let \(V_S\) be the irreducible spin-\(S\) space, and put \(\cH=V_S^{\otimes3}\), \(d=(2S+1)^3\), \(\tau=d^{-1}\Tr\). Write \(|n\rangle\) for the normalized product coherent state with axes \(n_i\), so that \(d\int |n\rangle\langle n|\dd\nu=I\). The rotation representation \(U_g\) acts diagonally. Define the twirl
\[
 K_n=\int U_g|m\rangle\langle n|U_g^*\,\dd g,\qquad m=Fn,
\]
using Haar probability on \(\mathrm{SU}(2)\). Its conjugation action factors through \(\mathrm{SO}(3)\). The choice of coherent-state phases affects \(K_n\) by at most one scalar phase, which cancels in each dissipator. Put
\begin{equation}\label{weights}
 M(n)=\sum_i(I-n_i n_i^{\mathsf T}),\quad A_n=\tfrac12(M(n)+M(m)),\quad
 w_n=\sqrt{\det A_n},\quad \gamma=d S^{3/2}.
\end{equation}
Both \(w\) and the orbital measure are invariant under \(F\) and rotations. For observables we use
\[
 \mathcal D_J X=J^*XJ-\tfrac12\{J^*J,X\},\qquad
 L X=\gamma\int_X w_n(\mathcal D_{K_n} X+\mathcal D_{K_n^*} X)\dd\nu(n).
\]
Every jump commutes with \(Q^\alpha=\sum_j S_j^\alpha\). Pairing guarantees tracial reversibility, unitality and trace preservation. This Lindblad generator defines a completely positive semigroup. For Hermitian \(B\) its Dirichlet form is
\begin{equation}\label{dir}
 \mathcal E_S(B,B)=-\tau(BLB)=\frac{\gamma}{d}\int w_n\|[B,K_n]\|_{\HS}^2\dd\nu .
\end{equation}
The Hilbert--Schmidt norm is not normalized. Polarization defines the corresponding symmetric form on real observables. The apparent factor two in the jump activity is absent in \eqref{dir} because each of the two commutators contributes one half.

The distinction between covariance and conservation is essential \cite{CKJ,ARS}. Consider instead the rotationally covariant channel that measures \(n\) with the coherent positive operator-valued measure and prepares \(|Fn\rangle\). For a spin component the measured symbol is \(S n_i^\alpha\); the quantization of \(n_i^\alpha\) is \(S_i^\alpha/(S+1)\). As \(F\) preserves \(Q,D\), the adjoint channel multiplies both by \(S/(S+1)\). This is not strong charge conservation.

\section{Uniform activity, including nearly collinear spins}
\begin{theorem}\label{bound} For every allowed \(S\), the continuum-label operator
\[
 H_S=\gamma\int w_n(K_n^*K_n+K_nK_n^*)\dd\nu(n)
\quad\hbox{satisfies}\quad
 0\le H_S\le 2\pi^{5/2} I_{\cH}.
\]
No thermal averaging or removal of an exceptional neighborhood occurs in this estimate.
\end{theorem}
The familiar inverse-determinant norm of a noncollinear coherent intertwiner is not by itself an operator bound. We need a global orbital inequality, a geometric estimate comparing two determinants, and the resolution of the identity.

\begin{lemma}\label{overlap}
For \(u=(u_1,u_2,u_3)\) with \(M(u)>0\),
\[
 b(u)=\int |\langle u|U_g|u\rangle|\dd g
 \le \frac{\pi^{5/2}}{8}\frac{S^{-3/2}}{\sqrt{\det M(u)}} .
\]
\end{lemma}
\begin{proof}
In angle--axis coordinates \(g=(r,e)\), \(0\le r\le\pi\), \(e\in\mathbb S^2\), the absolute spin overlap is a product of the factors
\((1-\sin^2(r/2)(1-(e\cdot u_i)^2))^S\).
Consequently it is at most \(\exp[-S\sin^2(r/2)e^{\mathsf T}M(u)e]\).
In the ball \(y=re\), Haar probability has density
\((8\pi^2)^{-1}(\sin(r/2)/(r/2))^2\) with respect to Lebesgue measure. Use \(\sin(r/2)\ge r/\pi\), bound the density by its value at zero, and extend to \(\R^3\). The anisotropic Gaussian integral gives the stated constant.
\end{proof}

\begin{lemma}\label{geom}
For the equal-length trimer and its reflection, \(\det M(n)\le\det A_n\le64\det M(n)\).
\end{lemma}
\begin{proof}
Write \(M=M(n)\), so that \(M(m)=RMR^{\mathsf T}\). The lower inequality is log concavity of the determinant (and continuity). The only singular triples are collinear. There \(k=0\), \(F\) is the identity, and the weight vanishes. For a nonsingular triple let \(\lambda\) be the smallest eigenvalue of \(M\), \(v\) its unit eigenvector. The other eigenvalues are at most three. Their sum with \(\lambda\) is six. In particular the middle one is at least \(3/2\) and the largest at least two. Since \(\Tr A=6\), \(\det A\le8\). If \(\lambda\ge1/4\), the desired comparison follows from \(\det M\ge3\lambda\).

For \(0<\lambda<1/4\), decompose \(n_i=t_i+s_i\sqrt{1-|t_i|^2}\,v\), \(t_i\perp v\), \(s_i=\pm1\). Then \(\sum |t_i|^2=\lambda\). The sum of three signs is odd, so \(|Q\cdot v|\ge1-\lambda\) and \(|Q-(Q\cdot v)v|\le\sqrt{3\lambda}\). With \(q=Q/|Q|\), \(Rq=q\) gives
\[
 q^{\mathsf T}Aq=q^{\mathsf T}Mq\le\lambda+3\bigl(1-(q\cdot v)^2\bigr)
 \le \lambda+\frac{9\lambda}{(1-\lambda)^2}\le17\lambda.
\]
The two larger eigenvalues of \(A\) are each at most three, hence \(\det A\le153\lambda\le51\det M\). These rough estimates suffice for 64. No optimal determinant comparison is needed.
\end{proof}

\begin{proof}[Proof of Theorem \ref{bound}]
Let \(\psi\) be a unit vector. Write \(n_g=U_g|n\rangle\), \(m_g=U_g|m\rangle\), using kets with phases transported from the base label. Expanding the square of \(\int m_g\langle n_g|\psi\rangle\dd g\), and using \(2|xy|\le |x|^2+|y|^2\) with Haar invariance, gives
\[
 \|K_n\psi\|^2\le b(m)\int |\langle n_g|\psi\rangle|^2\dd g.
\]
By Lemmas \ref{overlap} and \ref{geom}, \(w_nb(m)\le \pi^{5/2}S^{-3/2}\), since \(M(n),M(m)\) are isospectral. Integrating the square against labels and applying the coherent resolution at fixed \(g\) supplies \(d^{-1}\). For \(K_n^*\) the roles reverse; \(m=Fn\) has the same label measure. Adding the two inequalities and multiplying by \(\gamma\) proves the assertion.
\end{proof}
The operator estimate uses only a measurable, measure-preserving, rotation-equivariant involution of three equal unit spins of the form \(m_i=R(n)n_i\), with a common orthogonal matrix satisfying \(R(n)Q=Q\). Indeed the eigenvalue comparison uses just this fixed vector, and the coherent-frame estimate uses invariance of label measure. The dipole and chirality conclusions, in contrast, use the specified reflection. The operator bound is per active triple, not independent of volume for a sum over a chain.

\section{The thermal classical form}
Let \(T_S f=d\int f(n)|n\rangle\langle n|\dd\nu\), the positive, unital product anti-Wick quantization. Its operator norm on bounded symbols is at most their supremum norm. Set \(c_0=1/(2\sqrt{2\pi})\).

\begin{theorem}\label{thermal}
For fixed smooth real \(f,h\) on \(X\),
\[
 \lim_{S\to\infty}-\tau\big[(T_S f)L(T_S h)\big]
 = c_0\int_X (f(Fn)-f(n))(h(Fn)-h(n))\dd\nu(n).
\]
Also \(\tau(H_S)\to 2c_0\). The limiting form is that of the classical generator \(2c_0(P_F-I)\), \(P_F f=f\circ F\).
\end{theorem}
\subsection{The orbit coefficient}
In the Hilbert--Schmidt space \(K_n\) is the orthogonal projection of \(X_n=|m\rangle\langle n|\) onto the invariant part of the diagonal action. Its squared norm is
\[
 \int \langle m|U_g|m\rangle\overline{\langle n|U_g|n\rangle}\dd g .
\]
In vectorized form this is a closed six-leg coherent intertwiner: the three outgoing directions and the three dual incoming directions sum to zero. The ensuing saddle and its determinant are the standard coherent-intertwiner calculation \cite{LS,BL}. In the convention \(\langle u_i|U_g|u_i\rangle=(\cos(r/2)-i(e\cdot u_i)\sin(r/2))^{2S}\), the linear phase cancels since \(\sum m_i=\sum n_i\). On putting \(y=\sqrt S\,re\), the integrand tends to \(\exp(-y^{\mathsf T}A_n y/2)\). For each noncollinear label, only the identity in \(\mathrm{SO}(3)\) maximizes the modulus. Lemma \ref{overlap}'s angle estimate gives an integrable Gaussian in the rescaled coordinates. Thus
\begin{equation}\label{normlimit}
 S^{3/2}\|K_n\|_{\HS}^2\longrightarrow
 \frac{(2\pi)^{3/2}}{8\pi^2\sqrt{\det A_n}}=\frac{c_0}{\sqrt{\det A_n}} .
\end{equation}
Absolute values in the unscaled orbit integral give \(\|K_n\|_{\HS}^2\le b(n)\), so
\(S^{3/2}w_n\|K_n\|_{\HS}^2\le\pi^{5/2}\) uniformly away from the zero-weight collinear set. This is a domination bound, not a uniform saddle expansion at singular labels. It proves the assertion about the thermal activity by integration. Figure~\ref{fig:orbit} compares the fixed-label limit with finite angular integrals.

\begin{figure}[htbp]
\centering
\includegraphics[width=.99\linewidth]{assets/orbital_checks.pdf}
\caption{\textbf{Finite-spin orbital integrals.} (A) The scaled quantity \(S^{3/2}w_n\|K_n\|_{\HS}^2\) for eight fixed triples; diamonds denote the orthogonal triple. The circles denote the other seven triples; the dashed line is \(c_0\). Both spin axes use base-two logarithms. (B) For that triple alone, the sum of squared commutators with \(S_i^\alpha/S\), divided by \(\|K_n\|_{\HS}^2\), is compared with the squared classical displacement four. Each marker uses the first of two scrambled Sobol integrations with \(32768\) rotations apiece. Markers overlap near the limits. These are finite quadratures, not uniform error estimates.}\label{fig:orbit}
\end{figure}

\subsection{Insertion of a fixed observable}
We give details of the passage from the orbit norm to the form. They matter because a classical description of a single postselected jump would not imply the statement. In the two Haar integrals arising from \eqref{dir}, take \(g\) as a common rotation and \(u=g^{-1}g'\) as relative rotation. For \(B=T_Sf=B^*\), before integration their commutator pairing is a sum of three types of terms. With \(p=n_g,\ q=m_g,\ p'=n_{g'},\ q'=m_{g'}\) (each is a ket), they are
\begin{align*}
 &\langle q|B^2|q'\rangle\langle p'|p\rangle,\qquad
 \langle q|q'\rangle\langle p'|B^2|p\rangle,\\
 &-2\langle q|B|q'\rangle\langle p'|B|p\rangle .
\end{align*}
The cross terms are identical by cyclicity of the trace, before either Haar integration. For \(u\) near the identity the uninserted product supplies the Gaussian of \eqref{normlimit}. On its \(S^{-1/2}\) scale the multipliers in the displayed terms tend to \(f(gm)^2,\ f(gn)^2,\ -2f(gm)f(gn)\), respectively.

For completeness, the coherent resolution gives the following elementary localization estimate for smooth \(f\). If \(\delta(x,y)\) is product geodesic distance, then
\begin{align*}
 |\langle x|T_Sf|y\rangle|&\le C_f e^{-cS\delta(x,y)^2},\\
 |\langle x|T_S f|y\rangle-f(x)\langle x|y\rangle|
 &\le C_f(S^{-1/2}+\delta(x,y))e^{-cS\delta(x,y)^2}.
\end{align*}
Indeed the two overlaps at the variable of integration \(z\) are bounded by \(\exp[-cS(\delta(x,z)^2+\delta(z,y)^2)]\). Subtracting \(f(x)\) gains a Lipschitz factor \(\delta(x,z)\), and the six-dimensional Gaussian volume cancels the factor \(d\). The same estimate with leading term \(f(x)^2\langle x|y\rangle\) holds for \(B^2\). Indeed, insert two resolutions and subtract \(f(x)^2\) inside the double integral. The difference of symbols is bounded by \(C_f(\delta(x,z)+\delta(x,z'))\). The three overlap factors localize \(x,z,z',y\) along a chain: half the Gaussian exponent bounds \(\delta(x,y)^2\) by the triangle inequality, and integrating the remainder leaves \(O_f(S^{-1/2})\) after the two factors of \(d\). This argument only uses fixed-symbol Lipschitz constants, not operator-norm control uniform in the symbol degree. At fixed noncollinear \(n\), \(\delta(gn,g'n)^2\) and \(\delta(gm,g'm)^2\) are nondegenerate quadratic forms in relative rotation near the identity, and bounded away from zero outside any fixed identity neighborhood. The displayed bounds give dominated convergence after rescaling the angular variables, uniformly in \(g\) for this label. The resulting scaled squared commutator is \(c_0w_n^{-1}\int_g |f(gm)-f(gn)|^2\dd g\). The bound
\(\|[B,K_n]\|_{\HS}\le2\|f\|_\infty\|K_n\|_{\HS}\)
and the preceding weighted domination permit the label integration. Rotation invariance removes the remaining \(g\)-average. Polarization finishes the proof of Theorem \ref{thermal}.

For components, \(S_i^\alpha/S=(1+1/S)T_S n_i^\alpha\), by the one-spin coherent resolution \cite{ARS}. The limiting total local motion is
\[
 c_0\int\sum_i |(Fn)_i-n_i|^2\dd\nu(n)>0 .
\]
Positivity follows from the orthogonal example and continuity on a neighborhood. The three normalized dipole components instead have vanishing limiting form. The pair-dot symbol is invariant under \(F\) and also has zero limiting loss. The chirality is negated, with \(\int\chi^2\dd\nu=2/9\) by isotropy and independence, so its limiting loss is \(8c_0/9\). The determinant weight in \eqref{weights} cancels the orbital denominator in \eqref{normlimit}, making the coefficient of the classical form independent of configuration.

\section{How much dipole loss is unavoidable?}
Let \(D^\alpha=\sum_j x_j S_j^\alpha\), where \(x_j=j\) for consecutive unit-spaced sites \(j=0,\ldots,m-1\). Only the general lower bound below allows arbitrary distinct fixed \(x_j\). A change of origin does not affect a total-spin scalar. Define
\[
 \eta_m(S)=\inf_{\substack{[X,Q^\alpha]=0\\X\notin \mathbb C I}}
 \frac{\sum_\alpha\|[X,D^\alpha]\|_{\HS}^2}
      {\sum_{j,\alpha}\|[X,S_j^\alpha]\|_{\HS}^2}.
\]
The denominator is nonzero. This definition concerns all scalar operators, not specifically the orbit kernels above. The ratio is unchanged by trace normalization. Its lower bound applies to sums of squared commutators and hence to any nontrivial paired scalar dissipator. The same interpretation holds for a bistochastic channel with adjoint \(\Phi^*(B)=\sum_\ell K_\ell^* B K_\ell\). Expanding the squares for Hermitian \(B\) gives \(\Tr[B(B-\Phi^*B)]=\tfrac12\sum_\ell\|[K_\ell,B]\|_{\HS}^2\). Thus fixing all \(Q^\alpha\) makes each \(K_\ell\) scalar under total spin, so the ratio bound applies term by term. At finite \(S\), nonzero local motion then requires nonzero dipole loss.

\begin{proposition}\label{eta3}
For three consecutive sites, \(\eta_3(S)=1/(3\lfloor S\rfloor+2)\).
\end{proposition}
\begin{proof}
Under adjoint action, \(\mathrm{End}(V_S)=\bigoplus_{\ell=0}^{2S}V_\ell\). Denote the three site adjoint generators by \(J_0,J_1,J_2\). In a rank triple \(a,b,c\), the scalar line exists if and only if the triangle inequalities hold. Writing \(C_j=j(j+1), A=C_a+C_c,\ B=C_b\), the local sum of squared commutators is multiplication by \(A+B\). Shifting the origin to site 1 gives \(D=J_2-J_0\) in the adjoint representation. On the scalar, \((J_0+J_2)^2=J_1^2\), so \((J_2-J_0)^2=2A-B\). For a mixture of sectors the ratio is a denominator-weighted mean. The identity sector contributes zero to both forms and may be discarded. It suffices to minimize \((2A-B)/(A+B)\) on individual nonzero sectors.

For \(b>0\), this means maximizing \(B/A\). The minimal \(A\) at fixed \(b\) occurs at \(a+c=b\) with the two ranks as equal as possible, by monotonicity and discrete convexity of \(C_j\). Writing \(u=\lfloor b/2\rfloor\), either parity gives \(B/A=2-1/(u+1)\), and the largest allowed \(u\) is \(\lfloor S\rfloor\). Sectors with \(b=0\) and nonzero denominator give the larger ratio two. This proves the formula, including \(S=1/2\) where ranks \(0,1,1\) attain it. At \(S=1\), the contraction of the endpoint spin vectors against the middle-site traceless spin quadrupole realizes the ranks \(1,2,1\).
\end{proof}

\begin{theorem}\label{eta4}
For four consecutive sites \(\eta_4(S)\asymp S^{-4/3}\) as \(S\to\infty\). For fixed \(m\ge2\) on distinct fixed sites the lower bound \(\eta_m(S)\ge c_m S^{-2+2/(m-1)}\) holds with a geometry-dependent constant.
\end{theorem}
\begin{proof}
For the lower bound, view \(J_j\) as generators on \(\mathrm{SU}(2)^m\). The sum of squares of the six components of \(Q\) and \(D\) is \(K\). The full Casimir is \(T=\sum J_j^2\). Brackets of length up to \(m-1\) give the components of the moments of degrees \(0,\ldots,m-1\), which generate by the Vandermonde argument. The compact-group representation estimate \cite[Eq.~(3.5)]{DR}, based on subellipticity \cite{RS}, lower bounds each eigenvalue of \((I+K)^{1/2}\) by a constant times \((1+T)^{1/(2(m-1))}\). Here \(T\) is scalar on the representation. Squaring gives \(I+K\ge c_m(1+T)^{1/(m-1)}\) in each irreducible product representation. For large \(T\) absorb the additive constant. Among finitely many nontrivial low-Casimir representations \(K\) has a positive lowest eigenvalue since any kernel vector would be fixed by every generating field and bracket. On the scalar subspace \(Q=0\), and \(T\le m(2S)(2S+1)\). Division by \(T>0\) proves the asserted bound. This step is an application of known subellipticity, not a new general estimate.

For the upper bound matching that exponent at four sites, choose on-site ranks
\((n,3n,3n,n)\), \(3n\le2S\), with \(n\ge1\). Couple the first two and last two to the same \(k\) and then to spin zero, giving \(2n\le k\le4n\). The denominator is \(20n^2+8n\). In this basis \(D^2\) is tridiagonal. Write \(z=k(k+1)\) and choose phases so the off-diagonal connecting \(k-1,k\) is \(-t_k\). Explicitly,
\begin{align}
 d_k&=-22n^2-4n+\tfrac72z +2n^2(4n+1)^2/z,\label{diag}\\
 t_k&=\frac{(k^2-4n^2)((4n+1)^2-k^2)}{2k\sqrt{4k^2-1}},
 \qquad t_{2n}=t_{4n+1}=0 . \label{off}
\end{align}
Here are details for checking the recoupling. For general ranks \(a,b,c,d'\), the identity on the singlet is
\(D^2=(7C_a+2C_b-C_c+2C_{d'})I+8J_0\cdot J_1+2J_0\cdot J_2\).
The first scalar product is \((z-C_a-C_b)/2\). Projecting \(J_0,J_2\) along their respective pair spins gives diagonal element \(-(z+C_a-C_b)(z+C_c-C_{d'})/(4z)\) for the second scalar product when \(k>0\). At \(k=0\) the individual pair spins are singlets, so that diagonal element is zero. The binomial family itself has \(k\ge2n>0\). Its off-diagonal magnitude for \(2J_0\cdot J_2\) is
\[
 \frac{\sqrt{[k^2-(a-b)^2][(a+b+1)^2-k^2]
                    [k^2-(c-d')^2][(c+d'+1)^2-k^2]}}
      {2k\sqrt{4k^2-1}} .
\]
This is the spin-vector coupling rule between adjacent pair ranks (equivalently the change between the \(01\) and \(02\) coupling bases by a Wigner \(6j\) matrix). Substitution yields \eqref{diag}--\eqref{off}.

Set \(r=k-2n\) and \(V_r=d_k-t_k-t_{k+1}\). The form is a weighted discrete gradient plus the diagonal \(V_r\). For \(0\le r\le2n\), \(t_{k+1}\le Cn(r+1)\), \(V_r\le C(r+1)^2\) with absolute \(C\). To detail the cancellation in the latter estimate, set \(b_k=(k^2-4n^2)((4n+1)^2-k^2)/(4k^2)\le t_k\). Writing \(B=2n(4n+1)\), the exact cancellation is
\[
 d_k-b_k-b_{k+1}=\frac{(2z-B)^2}{z}+\frac{B^2}{4z^2}-\frac14.
\]
Indeed \(2z-B=8nr+2r^2+2r+2n\), with \(0\le r\le 2n\) and \(z\ge4n^2\). The square term is \(O((r+1)^2)\) and \(B/z\) is bounded. Since \(t_k\ge b_k\), this proves the required one-sided estimate on \(V_r\), including both endpoints. Choose the unit trial vector proportional to \(\exp(-r/w)\), \(w=n^{1/3}\). Its second moment is \(O(w^2)\), its weighted difference sum is \(O(n/w)\) by \(|1-e^{-1/w}|\le1/w\). The Rayleigh numerator is thus \(O(n^{2/3})\). Taking \(n=\lfloor 2S/3\rfloor\) gives the upper bound as \(S\to\infty\).
\end{proof}
The four-site exponent refutes a support-independent inverse-spin lower bound. It does not say the binomial rank choice is the exact finite-\(S\) optimizer. If on-site ranks are bounded independently of \(S\), only finitely many nontrivial sectors remain and their positive ratios have a positive lower bound. Figure~\ref{fig:ranks} compares the unrestricted finite-spin minima with the restricted rank-family calculation. Growing tensor rank is a resource in Theorem \ref{eta4}; bounded activity alone does not bound implementation complexity.

\begin{figure}[htbp]
\centering
\includegraphics[width=.99\linewidth]{assets/finite_ranks.pdf}
\caption{\textbf{A global minimum versus a single four-site sector.} (A, logarithmic vertical axis) At each allowed spin through \(S=12\), the trimer values coincide with Proposition~\ref{eta3}; the four-site points are numerical minima over all nontrivial singlet rank sectors, up to reversal. (B, logarithmic horizontal axis) For ranks \((n,3n,3n,n)\), squares show the lowest eigenvalue of the tridiagonal \(D^2\) matrix divided by \(n^{2/3}\). The dashed line is the separate half-line model's discretized ground value on \(0\le y\le4\) (\(8000\) cells; see Section~\ref{finite}); it is not a proved limiting constant.}\label{fig:ranks}
\end{figure}

\section{Finite tests of the local mechanisms}\label{finite}
The table uses paired-jump activity with \(\gamma=dS^{3/2}\). This factor cancels in all activity ratios.

\begin{samepage}\paragraph{Group projection and angular integration.}
In the total-spin decomposition \(\cH=\bigoplus_J V_J\otimes W_J\), Schur averaging leaves the identity in each \(V_J\) and the partial trace of \(|m\rangle\langle n|\) divided by \(2J+1\) on \(W_J\). On \(1024\) common independent triples, this gives
\[
\begin{array}{c@{\qquad}rr}
\toprule S&\lambda_{\max}(H_S)\ \text{(sampled)}&\tau(H_S)\ \text{(sampled)}\\\midrule
1/2&0.35796&0.28154\\
1&0.45372&0.33996\\
2&0.52781&0.37066\\
3&0.56676&0.38032\\
4&0.59677&0.38496\\\bottomrule
\end{array}
\]
\end{samepage}
These maxima are not upper bounds for the continuum operator. Its limiting trace is \(2c_0=0.39894\ldots\). A separate integral of the exact spinor products used two scrambled Sobol sets of \(32768\) rotations for eight labels with a Gaussian importance density in the rotation vector. At \(S=256\), the mean \(S^{3/2}w_n\|K_n\|_{\HS}^2\) was \(0.19932\) versus \(c_0=0.19947\ldots\). For the orthogonal triple the squared-commutator sum divided by the squared kernel norm was \(4.01758\) versus its limit four. The maximum absolute displacement-ratio error across those eight labels was \(0.0194\). A further integration compared with Clebsch--Gordan matrices for the orthogonal triple at \(S=1/2,1,2,4\), with maximum relative discrepancy in squared kernel norms below \(4.7\times10^{-5}\). A quadrature discrepancy is not a bound on the theorem's remainder.

At \(S=4\) the table gives a maximum-to-mean activity ratio of \(1.55\) with the theorem weight \(\sqrt{\det A_n}\). On a separate sample of \(128\) triples, weights \(1,\sqrt{\det A_n},\det A_n\) gave ratios \(4.28,2.92,2.09\), respectively. The corresponding total thermal losses of the normalized spins \(S_i^\alpha/S\), divided by maximum activity, were \(0.277,0.436,0.645\). Both samples use the same matrix \(A_n\) in \eqref{weights} and pair the jump with its adjoint. The empirical values \(1.55\) and \(2.92\) use different label draws, not different activity normalizations. Agreement of a postselected output with \(Fn\) (mean per-spin squared error \(0.0087\) at \(S=4\) in the same finite experiment) also does not measure the integrated generator.

\paragraph{Geometry and observable checks.}
With \(500000\) independent triples the largest observed determinant ratio \(\det A/\det M\) was \(7.06\); the mean of \(\sum_i|m_i-n_i|^2\) was \(1.79946\) with sampling standard error \(0.00242\). The resulting thermal-motion estimate is \(0.35894\). The identity
\mbox{\(\det M=3\sum_{i<j}|n_i\times n_j|^2-\chi^2\)}
gives a less cancellation-prone evaluation near the collinear set. A near-singular floating-point search gave an unreliable inverse ratio \(0.104\). A separate high-precision diagnostic gave values near \(1/9\) for an imposed plane reflection with \(a=c\). Those labels actually have \(D=0\), so the map defined here is the identity there and its inverse ratio is one away from collinearity. The diagnostic is not an evaluation of \(F\) on that family or a sharp constant for the theorem.

The forms for \(T_S(a\cdot b)\) and \(T_S\chi\), on the same \(1024\) labels at \(S=4\), were \(0.01221\) and \(0.06907\), versus classical limits zero and \(0.17731\). The exact chirality variance of \(T_S\chi\) is \(\frac29[S/(S+1)]^3\): tracing each site gives \(S(S+1)\delta_{\alpha\beta}/3\) and each spin symbol contributes \(1/(S+1)\). Diagonalization of the scalar multiplicity-block generators gave normalized autocorrelations at \(t=1\) of \(0.94569\) for pair-dot and \(0.54605\) for chirality at \(S=4\). Their classical one-trimer values are one and \(e^{-4c_0}=0.45028\ldots\). At \(t=8\) even the first observable had decayed to \(0.68612\) at this spin. Small-\(S\) leakage should not be hidden by a form limit.

\paragraph{Ranks and a finite layer experiment.}
Direct projection of four-site spin matrices up to dimension \(441\) and an independent \(6j\) recoupling check agree with the tridiagonal calculation to numerical precision. The rank scan modulo site reversal through \(2S=24\) contains \(160524\) nontrivial singlet sectors. Some finite optimizers are not the rank family used in the proof. Figure~\ref{fig:ranks} distinguishes the global rank scan from a calculation restricted to that family. In that family the boundary scaling \(r=n^{1/3}y\) suggests the half-line model \(-3\partial_y(y\partial_y)+16y^2\) with regular endpoint. A finite-volume discretization gives a ground value near \(4.87744\), versus \(\lambda_{\min}/n^{2/3}=4.80836\) at \(n=20480\). Neither convergence of this constant nor optimality of a global constant is asserted.

A separate classical calculation on a \(96\)-site ring with \(1024\) replicas used an independent offset for each replica and layer. Within each layer, each disjoint triple was reflected independently with probability \(1/2\). These were not Poisson clocks. A common-offset implementation had failed an adjacent-swap control and was not used for the reported fit. Over \(20000\) layers the three lowest adequately decaying fitted modes (\(p=2\pi j/96,\ j=4,5,6\)) gave effective lattice fourth-order coefficients near \(0.0056,0.0058,0.0060\) in layer units (fitted rate divided by \((2-2\cos p)^2\)). Regressing the logarithms of those three rates against \(\log p\) gave an effective exponent of \(4.13\). Mode \(j=3\) did not enter the fitting window often enough. These fits were reproduced from the stored correlation and error series, without a new trajectory simulation. They are not asymptotic coefficients.

\section{Why the local statements stop here}
Theorem \ref{thermal} is weaker than strong convergence of generators or Mosco convergence of forms \cite[Def.~4.6 and Thm.~4.1]{ACR}. To see what can go wrong in general, take an orthonormal basis consisting of a constant vector and \(e_0,e_1,\ldots\). This is an abstract Hilbert-space example, not a Lindblad construction. For \(j\ge1\), let \(L_j\) act on \(e_0,e_j\) by the matrix with diagonal \(-1\) and off-diagonal \(1/2\), and vanish elsewhere. Its norm is \(3/2\). Fixed-test matrix elements converge to those of \(-|e_0\rangle\langle e_0|\), but \(\langle e_0,e^{tL_j}e_0\rangle=e^{-t}\cosh(t/2)\), not \(e^{-t}\). The weakly convergent sequence \(e_0+\tfrac12e_j\rightharpoonup e_0\) has energy \(3/4\), below the proposed limiting energy one. This illustrates escape and return; it is not a counterexample to the particular quantized collision.

Likewise, an initial slope does not fix a slow pole. The positive Hermitian matrix with diagonal \(p^2,1+p^2\) and off-diagonal \(ip,-ip\) has determinant \(p^4\); its slow eigenvalue is \(p^4+O(p^6)\), although the initial slope for the first coordinate has magnitude \(p^2\). Hidden fields and memory cannot be excluded by an equal-time loss estimate. We have no proof of ergodicity, positive macroscopic fourth-order transport coefficient, or \(S\)-dependent time window. Even convergence at each fixed time would not control relative errors at \(t\) of order \(p^{-4}\).

The orbital determinant and its cancellation have precedents in coherent intertwiners \cite{LS,BL} and orbit-volume corrections in regular geometric reduction \cite{HK}. Those are not new principles of quantization here. The subject of Theorems \ref{bound} and \ref{thermal} is the joint all-label activity estimate and identification of the thermal form for a specified noncanonical strongly conserving collision with this weight. Beyond that setting we make no priority or realization claim.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at the EQP.ai research laboratory, selected the problems, substantially developed research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations and literature analysis. OpenAI Astra 6.2 Ultra assisted with manuscript preparation and replay of finite calculations. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}